\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Zero Packing Dimension for Exceptional Slopes in the Fully Inhomogeneous p-Adic Littlewood Problem},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\ZP}{\mathbb Z[1/p]}

\newcommand{\TT}{\mathbb T}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sL}{\mathrm{SL}_2}

\newcommand{\dd}{\mathrm d}

\title[Zero Packing Dimension for \texorpdfstring{$p$}{p}-Adic Littlewood Exceptions]{Zero Packing Dimension for Exceptional Slopes in the Fully Inhomogeneous \texorpdfstring{$p$}{p}-Adic Littlewood Problem}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
Fix a prime $p$. We prove that the set $E_p$ of real slopes $\alpha\in\TT$ admitting even one exceptional pair of real and $p$-adic shifts $(\delta,\kappa)\in\TT\times\Zp$ for the fully inhomogeneous $p$-adic Littlewood problem lies in a countable union of compact $p^2$-forward-invariant sets of upper box dimension zero, and therefore has packing and Hausdorff dimension zero (and likewise for $\bigcup_p E_p$). Outside this cover, at every fixed accuracy $\epsilon>0$ a common denominator interval $[p^k,Rp^k]$ succeeds uniformly for all shifts at arbitrarily large scales, and every slope of positive base-$p$ word entropy achieves positive upper Banach density of good scales. The proof establishes an averaged equidistribution theorem on $\sL(\R)\times\sL(\Qp)/\sL(\ZP)$ for lifted positive-entropy digit processes using Einsiedler--Kleinbock measure rigidity, isolating dependence on Aka, Gorodnik, Vishe, and Yifrach (\arx{2609.26137}) to the existence of a single all-shifts irrational slope---which is replaced at accuracy $1/10$ for $p\in\{2,3,5\}$ by a short explicit finite certificate.
\end{abstract}

\maketitle

\section{The exception set}
Write $\TT=\R/\Z$ and use $\|\cdot\|$ for distance to the nearest integer.
All denominators are signed integers. For $\alpha,\delta\in\TT$,
$\kappa\in\Zp$ set
\[
 f_\alpha(q;\delta,\kappa)=|q|\,\|q\alpha+\delta\|\,|q+\kappa|_p.
\]
Let $E_p$ be the set of $\alpha$ for which
$\liminf_{|q|\to\infty} f_\alpha(q;\delta,\kappa)>0$ for at least one
$(\delta,\kappa)$. For $R\ge2$ an integer write
\[
 V_{p,R}(\alpha,k)=
 \max_{\delta\in\TT,\ \kappa\in\Zp}\ 
 \min_{p^k\le |q|\le Rp^k} f_\alpha(q;\delta,\kappa).
\]

\begin{theorem}\label{main}
For each prime $p$ and $\epsilon>0$ there is a finite integer
$R=R(p,\epsilon)$ with the following property. For each integer $K\ge0$,
\[
 \{\alpha\in\TT: V_{p,R}(\alpha,k)\ge\epsilon
                         \text{ for all } k\ge K\}
\]
is contained in a compact forward-invariant set for multiplication by
$p^2$ of upper box dimension zero. Consequently $E_p$ has packing and
Hausdorff dimension zero. This conclusion also holds for the union of
$E_p$ over all primes.
\end{theorem}

The scale $k$ must work for every target, and the choice of $q$ inside
the interval can depend on the target. Section~\ref{exact} gives explicit ratios at one accuracy for three
primes. The general proof is nonquantitative. In particular the assertions concern absolute values of
denominators and do not prescribe a sign.

\begin{corollary}\label{word}
Let $P_\alpha(n)$ count the different length-$n$ blocks occurring anywhere
in the base-$p$ fractional digits of $\alpha$. If
$\limsup_n n^{-1}\log P_\alpha(n)>0$, then for every $\epsilon>0$ there
are arbitrarily large $k$ with $V_{p,R(p,\epsilon)}(\alpha,k)<\epsilon$.
\end{corollary}
\begin{proof}
A compact forward-invariant set for multiplication by $p^2$ of upper
box dimension zero meets $\exp(o(n))$ grid cells of length $p^{-n}$.
All even starting positions yield at most this many blocks. Odd starting
positions are covered using the Lipschitz image under multiplication
by $p$. Endpoint conventions cost at most a constant factor.
\end{proof}

For fixed $\epsilon$ and $K$, the weaker set where a single pair
$(\delta,\kappa)$ has $f_\alpha(q;\delta,\kappa)\ge\epsilon$ for every
$|q|\ge p^K$ is included in the displayed set in Theorem~\ref{main}.
Taking countably many thresholds gives the assertion about $E_p$, since
packing dimension is countably stable and bounded by upper box dimension.
This is sharp as a dimension bound. If $\alpha$ is rational, choose
$\delta$ outside the finite set of residues $-q\alpha$ and take
$\kappa=0$. The distance factor is bounded away from zero and
$|q||q|_p\ge1$. Thus $E_p$ itself is dense and has upper box dimension
one. The compact cover is important.

\paragraph{Previously known inputs.}
Einsiedler and Kleinbock~\cite{EK} obtain zero-dimensional exceptions
for the homogeneous problem. Their Corollary 3.2 supplies the measure
rigidity input below. Aka, Gorodnik, Vishe and Yifrach~\cite{AGVY} prove
the fully inhomogeneous assertion for almost every slope and for every
quadratic irrational. We use only the existence of one irrational slope
with that property. We give the transfer from a single slope to compact
sets of upper box dimension zero in detail. Thus the dependence on the
recent preprint is isolated in a single existence statement. The
dynamical theorem in Section~\ref{rig} is independent of that preprint.
See also Chow and Jones~\cite{CJ} for metric results in the mixed setting.

\section{A compact family of all translated lattices}\label{grids}
Set
\[
 G=\sL(\R)\times\sL(\Qp),\qquad \Gamma=\sL(\ZP),\qquad X=G/\Gamma ,
\]
where the embedding of $\Gamma$ is diagonal. Write $m_X$ for Haar
probability. For $x=g\Gamma$ write $\Lambda_x=g(\ZP)^2$, with the module
embedded diagonally in $\R^2\times\Qp^2$. Each translate $\Lambda_x+v$
is called a grid over $x$. The translations are parametrized by the
compact quotient $(\R^2\times\Qp^2)/\Lambda_x$. Indeed in the standard
module one first removes the $p$-adic fractional parts, then reduces the
real coordinates modulo one. A compact set of representatives is
$[0,1]^2\times\Zp^2$. Use the matrices
\[
 L_x=\mat{1}{0}{x}{1},\quad W=\mat{0}{1}{-1}{0},\quad
 a_t=(\diag(e^{-t},e^t),I),\quad h_n=(I,\diag(p^n,p^{-n})).
\]
The point
\[
 \rho(x,z)=(L_{-x},WL_z)\Gamma,\qquad x\in\R,\quad z\in\Zp,
\]
satisfies $\rho(x-j,z+j)=\rho(x,z)$ for all $j\in\Z$.
Set $b=p^2$, $s=\log p$ and $D=a_s h_1$. Right multiplication by the
inverse of the diagonal copy of $\diag(p^{-1},p)$ gives
\begin{equation}\label{D}
 D\rho(x,z)=\rho(bx,bz).
\end{equation}
In fact $W^{-1}\diag(p,p^{-1})W=\diag(p^{-1},p)$, and conjugation by
this last matrix multiplies the lower entry of $L_x$ by $b$.

\begin{lemma}\label{target}
Given $\epsilon>0$ there are a nonempty open set $U\subset X$ and a
constant $C>1$ such that every grid above every $x\in U$ contains a
vector $(v_1,v_2;v_3,v_4)$ satisfying
\begin{equation}\label{good}
 1<|v_1|<C,\qquad v_3,v_4\in\Zp,\qquad
 |v_1v_2|\,|v_4|_p<\epsilon .
\end{equation}
\end{lemma}
\begin{proof}
Choose one irrational $\alpha_0$ for which the liminf is zero for all
shifts, by~\cite[Theorem 1.1]{AGVY}. Take $x_0=\rho(\alpha_0,0)$.
Every grid above $x_0$ can be represented as
\[
 (q+u,\ r-\alpha_0 q+v;\ r+w,\ -q+y),\qquad q,r\in\ZP ,
\]
for fixed $u,v\in\R$, $w,y\in\Zp$. The integral $p$-adic translation
coordinates are obtained by changing representatives using $W(\ZP)^2$.
Restrict to ordinary integers $q,r$. Apply the assumed property at shifts
$-v,-y$ and choose $r$ nearest to $\alpha_0q-v$. Along arbitrarily large
$|q|$ the product in~\eqref{good} tends to zero, since
$|q+u|/|q|\to1$.

For each grid we have now found a witness with $|v_1|>1$ and a finite
strict upper bound on $|v_1|$. The inequalities are open, including
$p$-integrality since $\Zp$ is open in $\Qp$. More explicitly, for a
representative $g$ near $g_0$ and translation $g w'$ with $w'$ in the
fixed compact representative set above, a given witness has the form
$g(d+w')$ with fixed $d\in(\ZP)^2$. It persists in a product
neighbourhood of $(g_0,w')$. A finite subcover in $w'$ gives a common
neighbourhood of $g_0$ and a common $C$. Project to $X$.
\end{proof}

\begin{lemma}\label{window}
If $a_t h_n\rho(\alpha,0)\in U$ for $n\ge0,\ t\ge0$, then with
$k=\lfloor n+t/s\rfloor$ and $R=\lceil pC\rceil$,
$V_{p,R}(\alpha,k)<\epsilon$.
\end{lemma}
\begin{proof}
For arbitrary shifts use the grid
\[
 (q,\ r-\alpha q-\delta;\ r,\ -q-\kappa),\qquad q,r\in\ZP .
\]
Act on the real pair by $p^{-n}\diag(e^{-t},e^t)$ and on the $p$-adic
pair by $\diag(1,p^{-2n})$. This gives a grid over $a_t h_n\rho(\alpha,0)$.
Indeed the two actions together are $a_t h_n$ times the common scalar
$p^{-n}$, and that scalar preserves the diagonal module as a set. It
also scales the translation, which is allowed since the target property
holds in \emph{every} grid. The resulting vector is
\[
 \left(p^{-n}e^{-t}q,\ p^{-n}e^t(r-\alpha q-\delta);
             \ r,\ -p^{-2n}(q+\kappa)\right).
\]
For the witness from Lemma~\ref{target}, $p$-integrality forces $r,q$
to belong to $\ZP\cap\Zp=\Z$. The product of the two real scale factors
cancels $|p^{-2n}|_p$. Hence $f_\alpha(q;\delta,\kappa)<\epsilon$ and
$p^k\le p^ne^t<|q|<Cp^ne^t\le Rp^k$. The maximum is attained since
the space of shifts is compact and the minimum is over a finite set of
continuous functions. This gives the strict inequality uniformly.
\end{proof}

\section{An averaged equidistribution theorem}\label{rig}
Let $\Omega=\{0,\dots,b-1\}^{\Z}$, with left shift $\sigma$. For
$\omega\in\Omega$ define
\[
 x(\omega)=\sum_{j\ge1}\omega_j b^{-j},\qquad
 z(\omega)=\sum_{j\ge0}\omega_{-j} b^j\in\Zp,\qquad
 \pi(\omega)=\rho(x(\omega),z(\omega)).
\]
Here the second sum converges in the $p$-adic metric. Both coordinates
are continuous with the real one valued in $[0,1]$. By~\eqref{D},
$\pi\sigma=D\pi$ because the next digit is subtracted from $bx$
and added to $bz$.

\begin{theorem}\label{aver}
For every shift-invariant ergodic probability $\mu$ on $\Omega$ with
positive entropy, if $\lambda=\pi_*\mu$ then
\[
 \frac1T\int_0^T (a_t)_*\lambda\,\dd t
        \ \longrightarrow\ m_X\qquad (T\to\infty).
\]
\end{theorem}

This is an assertion about averages of translated measures. We need no
pointwise genericity claim. Compare the averaged equidistribution results
of Shi~\cite{Shi}, and the treatment of escape for translated geodesic
measures by Aka and Gonen Cohen~\cite{AGC}. Here the starting law is a
two-sided digit process. We prove tightness and the source of positive
entropy explicitly.

\subsection{Two possible futures}
Write $\mathcal F_i$ for the digits with indices $\le i$ and $\theta$
for the random conditional distribution of $x(\omega)$ given
$\mathcal F_0$. Then $\theta$ is nonatomic almost surely.
Indeed the conditional probability of the realized length-$m$ future
word is the product of the successive conditional digit probabilities.
The negative logarithm divided by $m$ converges almost surely to the
entropy by the ergodic theorem and the one-symbol conditional entropy
formula. Thus for almost every past, almost every future has conditional
mass zero. There are at most two codings per real value. In particular
\begin{equation}\label{conc}
 \omega_*(d):=\mathbb E_\mu\sup_{u\in\R}\theta([u-d,u+d])
       \longrightarrow0\quad(d\downarrow0).
\end{equation}
This follows by compactness and bounded convergence. One may use
rational centres with doubled radii for a measurable majorant.
By stationarity the same estimate holds for $x(\sigma^i\omega)$ given
$\mathcal F_i$, uniformly in $i$.

\subsection{Controlling the shortest vector}
For a given real coordinate $x=x(\omega)$ put
\[
 \Lambda_i^\infty=\diag(p^{-i},p^i)L_{-x}\Z^2,\qquad
 H_i=\max(0,-\log\lambda_1(\Lambda_i^\infty)),
\]
where $\lambda_1$ is Euclidean shortest length. We have $H_0=0$ and
$|H_{i+j}-H_i|\le js$ for $i,j\ge0$. When $H_i\ge\log4$ the shortest
vector is unique up to sign by the determinant bound. Call its line
nearly horizontal if $|v_2|\le d|v_1|$, $0<d<1$.

\begin{lemma}\label{horizontal}
At each $i\ge0$ the probability of $H_i\ge\log4$ with a nearly
horizontal shortest line is at most $\omega_*(d)$.
\end{lemma}
\begin{proof}
A vector of that kind has the form
$(p^{-i}q,p^i(r-qx))^{\mathsf T}$ with
$1\le |q|\le p^i/4$ and $|x-r/q|\le d b^{-i}$.
Given $\mathcal F_i$, the value of $x$ lies in a specified interval
of length $b^{-i}$ and its rescaled remainder is $x(\sigma^i\omega)$.
There is at most one eligible rational in the interval enlarged by
$d b^{-i}$ on each side. Indeed distinct rationals with the stated
denominators are separated by at least $16 b^{-i}$. Apply~\eqref{conc}
to the resulting interval in the rescaled remainder.
\end{proof}

\begin{proposition}\label{tight}
The discrete averages $N^{-1}\sum_{i=0}^{N-1}(a_{is})_*\lambda$ are
uniformly tight on $X$.
\end{proposition}
\begin{proof}
Choose $J\ge1$ so large that
$p^J d/\sqrt{1+d^2}\ge p^{J/2}$ and put $B=2Js+\log4$.
For $F_i=(H_i-B)_+$ we claim
\begin{equation}\label{drift}
 F_{i+J}-F_i\le
 \tfrac32 Js\,{\bf1}_{\{H_i\ge\log4,\ \mathrm{near\ horizontal}\}}
 -\tfrac12 Js\,{\bf1}_{\{H_i>B+Js\}}.
\end{equation}
For $H_i\le B-Js$ the left side is zero. Above that threshold the
shortest vector at $i$ has length $<1/4$ even after applying the
next $J$ steps, since its initial length is $<e^{-Js}/4$.
It remains primitive and shortest, as an independent vector cannot
also have length below one. Unless nearly horizontal, it grows by at
least $p^J d/\sqrt{1+d^2}$. Therefore $F_i$ cannot increase in that
case and drops by at least $Js/2$ if $H_i>B+Js$. In the nearly
horizontal case the increase is at most $Js$. This proves~\eqref{drift}.

Summing in $i$ from $0$ to $N-1$ gives a nonnegative left side, since
the first $J$ values of $F_i$ are zero. Lemma~\ref{horizontal} yields
\[
 \frac1N\sum_{i=0}^{N-1}\mu\{H_i>B+Js\}\le 3\omega_*(d).
\]
This can be made arbitrarily small by first choosing $d$ small and
then fixing $J$. To pass to $X$, observe that the $p$-component of
our representatives lies in $\sL(\Zp)$. On the complementary height
range, Mahler compactness in $\sL(\R)/\sL(\Z)$ allows the real matrices
to be moved into a fixed compact set by right multiplication by
elements of $\sL(\Z)$. The same multipliers preserve the compact
$p$-component. This gives the required compact set in $X$.
\end{proof}

\subsection{An entropy test}
We include a short proof to specify exactly how the two futures are
used. The coupling in this argument need not be invariant.

\begin{lemma}\label{pair}
Let $T$ be an invertible probability-preserving homeomorphism of a
separable metric space with Borel probability $\nu$. Suppose a coupling
of $\nu$ with itself gives probability one to
\[
 y\ne y',\qquad \dist(T^{-j}y,T^{-j}y')\le C e^{-cj}
 \quad(j\ge0)
\]
for some fixed $C,c>0$. Then $h_\nu(T)>0$. The same conclusion holds
after restricting to any $T$-invariant measurable set of positive mass
and normalizing.
\end{lemma}
\begin{proof}
First, the two points have the same membership in any given invariant
set almost surely. Approximate its indicator in $L^1(\nu)$ by a bounded
Lipschitz function, apply that function at time $-j$, and use equality
of the two marginals and exponential closeness. Let $j$ go to infinity
and the approximation error go to zero. Thus restriction to such a set
gives a coupling of the normalized restriction with itself.

Suppose the entropy is zero. For a centre $z$ from a countable dense
set, almost every radius $r>0$ satisfies
\[
 \sum_{j\ge1}\nu\{y:|\dist(y,z)-r|\le C e^{-cj}\}<\infty
\]
by integration over $r$. Choose countably many such balls separating
points. For each ball the binary membership names of a coupled pair
coincide at all sufficiently negative times by Borel--Cantelli.
For a zero entropy stationary binary process the present is a measurable
function of its entire strict past, by the entropy formula. This applies
simultaneously at every integer time on a set of full measure for each
marginal. Induction from the common past gives equal present membership
in every ball. The points coincide, a contradiction.
\end{proof}

\subsection{Passing to the limit}
Let $\lambda_0$ be any subsequential limit of the discrete averages,
which are tight by Proposition~\ref{tight}. It is invariant under
$a_s$ and $D$, the latter since the original law is $D$-invariant and
the two actions commute. Hence $\lambda_0$ is invariant under $h_1$.
A corresponding continuous average limit is
\begin{equation}\label{avg}
 \nu=\frac1s\int_0^s(a_t)_*\lambda_0\,\dd t .
\end{equation}
Indeed split the interval into pieces of length $s$, with negligible
remainder. This $\nu$ is invariant under the entire
$\R\times\Z$ action $(t,n)\mapsto a_t h_n$.

For each $i$, draw two digit configurations conditionally independently
given their common past through $i$. Their $z$ coordinates coincide.
The points $y=a_{is}\pi(\omega)$ and $y'=a_{is}\pi(\omega')$ satisfy
\begin{equation}\label{coupling}
 y'=(L_\tau,I)y,\qquad
 \tau=x(\sigma^i\omega)-x(\sigma^i\omega') .
\end{equation}
In fact the difference of the initial real parameters is $b^{-i}$
times this difference, and conjugation by $a_{is}$ multiplies the
lower entry by $b^i$. The law of $\tau$ on $[-1,1]$ is independent of
$i$ and has no atom at zero by the conditional nonatomicity above.
Average the laws of $(y,\tau)$ and pass to a further subsequence.
The first marginal is $\lambda_0$, and the second is the same fixed
law. By continuity~\eqref{coupling} still gives the other marginal
$\lambda_0$. The real unipotent acts freely on $X$. An element of
a conjugate of $\Gamma$ with identity $p$-component is the identity.

Apply a common $a_t$ with $t$ uniform on $[0,s]$ to this pair. The
result is a coupling of $\nu$ with itself supported on distinct points
differing by a real lower unipotent of parameter at most $p^2$ in
magnitude. Under $a_{-j}$ the parameter shrinks by $e^{-2j}$. In the
quotient metric induced by a right-invariant group metric, Riemannian
on the real factor, the resulting distance is at most $C_pe^{-2j}$
uniformly in the points. Thus Lemma~\ref{pair} applies with $T=a_1$.

By Einsiedler--Kleinbock~\cite[Corollary 3.2]{EK}, every ergodic
component for this $\R\times\Z$ action having positive $a_1$ entropy
is Haar probability. If the zero-entropy components had positive total
weight, their union in the ergodic decomposition would give an invariant
restriction of positive mass with zero $a_1$ entropy, by the integral
formula for entropy. This contradicts Lemma~\ref{pair}. Thus
$\nu=m_X$. Every subsequential limit in~\eqref{avg} is the same, which
proves Theorem~\ref{aver}.

\section{Excluding a common target}
\begin{proposition}\label{avoid}
For any nonempty open $U\subset X$ and $T_0\ge0$, the set
\[
 \mathcal Z(U,T_0)=
 \{\omega\in\Omega:\ a_t h_n\pi(\omega)\notin U
             \ \text{for every }t\ge T_0,\ n\in\Z_{\ge0}\}
\]
is compact, forward shift-invariant and has topological entropy zero.
Its projection onto the real future modulo one is compact, forward
invariant for multiplication by $p^2$, and has upper box dimension zero.
\end{proposition}
\begin{proof}
Closedness follows by continuity. Forward invariance follows from
$\pi\sigma=D\pi$ since applying $D$ increases $t$ by $s$ and $n$ by one.
If $\mathcal Z(U,T_0)$ had positive entropy, the variational principle
and ergodic decomposition would give an ergodic invariant probability
of positive entropy supported there. Theorem~\ref{aver} gives convergence
to Haar for its lifted real diagonal averages. Taking $n=0$ shows that
all times $t\ge T_0$ miss $U$, impossible since Haar has full support.

For clarity, if the number of length-$m$ words in future positions
$1,\dots,m$ were exponential along a subsequence, choosing one point
for each such word would give an exponentially large separated set
for the first $m$ forward iterates in the shift metric. Hence the
number is $\exp(o(m))$ when the set is nonempty. The projection is
covered by this many intervals of length $b^{-m}$. It is compact and
forward invariant by the defining digit formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Use Lemmas~\ref{target} and~\ref{window} and put $T_0=Ks$. Represent
$\alpha\in[0,1)$ by its base-$b$ digits with all past digits zero.
This gives $\pi(\omega)=\rho(\alpha,0)$. If every displayed window with
$k\ge K$ fails at tolerance $\epsilon$, the sequence must belong to
$\mathcal Z(U,T_0)$ since $\lfloor n+t/s\rfloor\ge K$ for all the
tested times. Proposition~\ref{avoid} gives the asserted compact cover.
The dimension conclusions follow as explained after Corollary~\ref{word}.
\end{proof}

\paragraph{Quantifiers and limitations.}
For each prescribed accuracy there is one ratio $R$, valid for all
slopes outside the indicated countable union. Intersecting conclusions
for a sequence of accuracies tending to zero is legitimate. No bound
on the time of the first successful interval is asserted. The interval is selected before the shifts. A denominator inside
it may then be selected for each shift separately. A putative
irrational counterexample of zero digit entropy is not excluded. In
particular, this argument does not settle the unrestricted homogeneous
$p$-adic Littlewood conjecture.

\section{A further consequence for the frequency of good scales}
A compactness argument gives a more local version for a single slope.
For $S\subset\Z_{\ge0}$ write
$d^*(S)=\limsup_{N\to\infty}\sup_{m\ge0}|S\cap[m,m+N)|/N$ for upper
Banach density.

\begin{theorem}\label{freq}
Suppose $\limsup_n n^{-1}\log P_\alpha(n)>0$ in base $p$.
For every $\epsilon>0$ there are an integer $R'$ and a set of
$n\ge0$ of positive upper Banach density such that for every
$\delta\in\TT$ and $\kappa\in\Zp$ some $q\in\Z$ satisfies
\[
 p^{2n}\le |q|\le R'p^{2n},\quad q+\kappa\in p^{2n}\Zp,\quad
 f_\alpha(q;\delta,\kappa)<\epsilon .
\]
The ratio $R'$ may depend on $\alpha$ as well as $p$ and $\epsilon$.
\end{theorem}
\begin{proof}
Group the base-$p$ digits into consecutive pairs, obtaining a one-sided
base-$b$ sequence. Its orbit closure $Y$ has positive entropy. Indeed
each word of length $2m$ in the original alphabet is determined by a
base-$b$ word of length $m+1$ and its starting parity. Choose an ergodic
invariant probability of positive entropy on $Y$. Its real projection
cannot charge any of the compact invariant zero-box-dimensional sets
from Theorem~\ref{main}. Otherwise ergodicity gives such a set full
measure, since forward invariance implies invariance modulo null sets.
Only $\exp(o(m))$ digit cylinders of length $m$ can meet such a set,
including endpoint ambiguities, contradicting positive entropy.

Thus almost every real projection $x$ satisfies the all-shifts conclusion.
For some integer $J\ge2$, the open set of $x$ with
\[
 \max_{\delta',\kappa'}\ \min_{2\le|j|\le J}
 f_x(j;\delta',\kappa')<\epsilon/2
\]
has positive projected measure. The sets increase with $J$ and cover
all the good points by compactness of the shifts. Their preimages are
open in $Y$. Take a cylinder of positive measure contained in this
preimage. The original digit sequence visits this cylinder with positive
upper Banach density. Indeed arbitrarily long prefixes of a generic
point for this measure occur in the original sequence, and they contain
the cylinder word at positive frequency.

At such a visit $x=b^n\alpha\bmod1$. Given $\kappa$, select the ordinary
integer $0\le r<b^n$ with $r+\kappa\in b^n\Zp$. Use the defining
inequality for $j$ with $\delta'=r\alpha+\delta$ and
$\kappa'=(r+\kappa)/b^n$. Put $q=b^n j+r$. Then $q+\kappa$ has the
required divisibility, $b^n\le|q|\le(J+1)b^n$, and
\[
 f_\alpha(q;\delta,\kappa)
   =\frac{|b^n j+r|}{b^n|j|}f_x(j;\delta',\kappa')
   \le\tfrac32 f_x(j;\delta',\kappa')<\epsilon .
\]
This proves the claim with $R'=J+1$.
\end{proof}

\section{Explicit bounds without the one-slope input}\label{exact}
For $\epsilon=1/10$ the following finite argument replaces the appeal
to~\cite{AGVY} in Lemma~\ref{target}. The measure rigidity input remains
unchanged. It gives three concrete versions of Theorem~\ref{main}.
\begin{proposition}\label{finite}
The following interval ratios are admissible at accuracy $1/10$.
Here $M$ and $Q$ are auxiliary integers used in the proof.
\[
\begin{array}{c|r r|r|r}
p&M&Q&R&577M\ \text{cells tested}\\ \hline
2&32&47&96&18\,464\\
3&27&100&303&15\,579\\
5&125&251&1\,260&72\,125
\end{array}
\]
\end{proposition}
\begin{proof}
Consider the rational slope $x_0=239/577$ in the grid calculation of
Lemma~\ref{target}. After making $w,y$ integral at $p$, also arrange
$|u|\le1/2$ by translating by an ordinary integer lattice column. This
may change $v$ and $y$, still allowed to vary freely. We must cover
all real shifts $\delta=-v$ modulo one and all $\kappa=-y\in\Zp$.
For $\kappa\equiv a\bmod M$ and $2\le|q|\le Q$, we have
$|q+\kappa|_p\le1/\gcd(q+a,M)$, since $M$ is a power of $p$.
It suffices to cover the real circle for each $a$ by the open arcs
\[
 \|\delta+239q/577\|<\frac{\gcd(q+a,M)}{5(2|q|+1)} .
\]
Indeed, choosing $r$ nearest to $qx_0-v$ gives the strict product
bound $1/10$ even with the factor $|q|+1/2$ in place of $|q+u|$.

In units of $1/577$, set $c_q=(-239q)\bmod577$ and
\[
 d_{q,a}=\left\lfloor
 \frac{577\gcd(q+a,M)-1}{5(2|q|+1)}\right\rfloor.
\]
The arc contains every closed unit cell with left endpoint in the
integer range $[c_q-d_{q,a},c_q+d_{q,a})$ modulo $577$.
The subtraction of one enforces strict inequality at both endpoints.
Here is a complete finite check, with \texttt{gcd} from Python's
\texttt{math} module.
\begin{verbatim}
for M,Q in [(32,47),(27,100),(125,251)]:
    for a in range(M):
        cells = set()
        for q in range(-Q,Q+1):
            if abs(q) < 2: continue
            c = (-239*q) % 577
            d = (577*gcd(q+a,M)-1)//(5*(2*abs(q)+1))
            cells.update(j % 577 for j in range(c-d,c+d))
        assert len(cells) == 577
\end{verbatim}
We have $1<|q+u|<Q+1$ throughout. The compactness argument of
Lemma~\ref{target} applies with $C=Q+1$, giving $R=p(Q+1)$.
The rational slope is used for this fixed accuracy only.
\end{proof}

\appendix
\section{Checking the external input with signed denominators}
We spell out a way to read the one-slope input to Lemma~\ref{target}
directly from the grid results of~\cite{AGVY}. This also disambiguates
the absolute values in the two-sided liminf. The appendix still uses the
substantive grid theorem of that preprint.

Choose its determinant unit $u=u_K$ from Proposition 6.1 and an
irrational $\alpha_0\in(0,1)$ such that the lattice represented by
$(L_{1/\alpha_0},\diag(u,1))$ has dense orbit in their component
$X_u$. This choice is available by their Lemma 6.5. Use their
Proposition 6.1 on the grid translated by
$(0,\delta/\alpha_0;\,0,\kappa)$. Their acting matrices have real part
$p^{-n}\diag(e^t,e^{-t})$ and $p$-adic part
$\diag(v,p^{-2n}v^{-1})$ with $v$ a unit and $n\ge0$.
The two $p$-coordinates of a witnessing vector are
$vu a$ and $p^{-2n}v^{-1}(d+\kappa)$ for $a,d\in\ZP$.
Integrality of both implies $a,d\in\Z$. Substituting the real
coordinates in the nonzero product in their conclusion gives a sequence
with
\[
 0< |a|\,|a+d\alpha_0+\delta|\,|d+\kappa|_p\longrightarrow0 ,
\]
after multiplying by the fixed positive constant $\alpha_0$.
Bounded $d$ cannot occur along a subsequence, since for each such $d$
the nonzero products are bounded below as $a$ ranges over the integers.
For $|a|\ge\alpha_0|d|/2$, use $\|d\alpha_0+\delta\|\le
|a+d\alpha_0+\delta|$. In the other case, for large $|d|$,
$|a+d\alpha_0+\delta|\ge\alpha_0|d|/3$, and $|a|\ge1$.
Then $|d|\,|d+\kappa|_p$ itself tends to zero along such terms.
Either way $f_{\alpha_0}(d;\delta,\kappa)\to0$. The choice of the
irrational slope was independent of the grid translation.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). The general theorems (Theorems~\ref{main}, \ref{aver}, and~\ref{freq}) are proved analytically without computation; the explicit accuracy-$1/10$ ratios in Proposition~\ref{finite} rely on the short finite integer check printed in Section~\ref{exact} and independently verified in the accompanying archive. Independent human peer review and formal historical priority remain unestablished.

\end{document}